\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Enflo type, Hamming cubes and edge Markov type}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\cube}{\mathcal C}
\newcommand{\var}{\operatorname{Var}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\title{Enflo type, Hamming cubes and edge Markov type}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}

\begin{abstract}
We prove that a metric space fails to have Enflo type $p$ for every
$p>1$ if and only if it contains copies of each finite Hamming cube with
distortion arbitrarily close to one. The proof selects a face of a cube
maximizing an antipodal ratio and applies a scalar variance estimate to
the distances between translates. For connected unweighted graphs
with edge Markov type $2$ we prove a square-root lower bound on the
distortion of Hamming cubes. Together these results answer Question~7.10
of Naor and Peres in the negative. A second argument using weighted
paths and returns to a finite set gives the endpoint implication from
edge Markov type $2$ to Enflo type $2$.
\end{abstract}

\section{Two questions about nonlinear type}

For a finite set $I$ let $\cube_I=\{-1,1\}^I$ with the uniform probability
measure. Write $x^S$ for the result of reversing the signs in $S\subseteq I$,
$x^i=x^{\{i\}}$ and $-x=x^I$. We use $\cube_m$ when $I=[m]=\{1,\ldots,m\}$.
The Hamming distance $H(x,y)$ counts the coordinates on which $x,y$ differ.

A metric space $(X,d)$ has \emph{Enflo type $p$} with constant $T$ if for
every finite $I$ and every $f:\cube_I\to X$,
\begin{equation}\label{enflo}
 \E_x d(f(x),f(-x))^p
 \le T^p\sum_{i\in I}\E_x d(f(x),f(x^i))^p.
\end{equation}
It has nontrivial Enflo type if this holds for some $p>1$ and finite $T$.
By an embedding of $\cube_m$ with distortion at most $D$ we mean a map
$u:\cube_m\to X$ such that for some $a>0$,
\begin{equation}\label{bilip}
 aH(x,y)\le d(u(x),u(y))\le DaH(x,y)\qquad(x,y\in\cube_m).
\end{equation}
The scale $a$ can depend on the map and on $m$.

Bourgain, Milman and Wolfson \cite{BMW} identified Hamming cubes as
the obstruction to nontrivial BMW type. The BMW inequality uses quadratic
moments on both sides of \eqref{enflo} and replaces $T^p$ by
$T^2|I|^{2/p-1}$ for $|I|\ge1$. Naor \cite[\S2.4, p.~18]{Ribe} asked
whether the same obstruction characterizes nontrivial Enflo type.
The following result gives an affirmative answer.

\begin{theorem}\label{dich}
For every metric space $X$ the following conditions are equivalent.
\begin{enumerate}
 \item[(i)] $X$ has no Enflo type $p$ for any $p>1$.
 \item[(ii)] There exists a finite $D$ for which every $\cube_m$ embeds
 into $X$ with distortion at most $D$.
 \item[(iii)] For every $m\ge1$ and $\eps>0$, $\cube_m$ embeds into $X$
 with distortion at most $1+\eps$.
\end{enumerate}
\end{theorem}

For a connected undirected unweighted graph, write $V$ for the vertex
set and $d$ for the shortest-path metric. It has \emph{edge Markov type
$2$} with constant $K$ if the following holds. Let $P$ be a transition
matrix on any finite state space $\Omega$ with stationary probability
$\mu$, reversible in the sense $\mu(w)P(w,w')=\mu(w')P(w',w)$.
Start the chain $(Z_s)$ in $\mu$. For every $F:\Omega\to V$ satisfying
\[
 \mu(w)P(w,w')>0\ \Longrightarrow\ d(F(w),F(w'))=1
\]
and every integer $s\ge1$ we require
\begin{equation}\label{edge}
 \E d(F(Z_0),F(Z_s))^2\le K^2 s.
\end{equation}
The one-step second moment is exactly one. The map $F$ need not be
injective. Throughout we can take $K\ge1$ by testing an alternating
chain along one edge. A graph with one vertex satisfies \eqref{enflo}
trivially and will be omitted from the graph proofs.

\begin{theorem}\label{distortion}
If $V$ has edge Markov type $2$ with constant $K$, then every embedding
\eqref{bilip} into $V$ satisfies $\sqrt m\le150KD$.
\end{theorem}

\begin{corollary}\label{answer}
Every connected unweighted graph of edge Markov type $2$ has nontrivial
Enflo type. In particular the group asked for in Naor and Peres
\cite[Question~7.10]{NP} does not exist.
\end{corollary}

\begin{proof}
Otherwise Theorem~\ref{dich} would give embeddings with $D=2$ for
all $m$, contrary to Theorem~\ref{distortion} for $m>(300K)^2$.
For any group $G$ with a finite symmetric generating set $S$, omit
the identity and join $g$ to $gs$ for $s\in S$. The graph is connected,
and a path from $g$ to $h$ reads a word representing $g^{-1}h$.
Conversely any such word gives a path of its length. Thus the graph
metric is exactly the given word metric, for the same generating set
in \eqref{edge} and \eqref{enflo}. This includes every infinite finitely
generated group in the question.
\end{proof}

The proof of Corollary~\ref{answer} in Sections~\ref{sec:faces}
and~\ref{sec:paths} uses only finite averages. We also prove a stronger
result by a separate argument in Section~\ref{sec:trace}.

\begin{theorem}\label{endpoint}
There is a universal constant $C$ such that every connected unweighted
graph of edge Markov type $2$ with constant $K\ge1$ has Enflo type $2$
with constant at most $CK$.
\end{theorem}

For the lamplighter spaces of Gartland, Randrianantoanina and
Randrianarivony \cite[Theorem~1.1]{GRR}, nontrivial Enflo type and
exclusion of uniformly embedded Hamming cubes are equivalent to ordinary
Markov type $2$. Our graph arguments assume only \eqref{edge}.
They leave open the question following Question~7.10 in \cite{NP}
about ordinary Markov type $2$, which would require the inequality
for arbitrary step lengths with the one-step second moment on the right.

\section{Extracting a cube from an extremal face}\label{sec:faces}

We use a scalar estimate twice in the paper. If $g:\cube_I\to\mathbb R$
and $x,y$ are independent uniform vertices, then
\begin{equation}\label{poincare}
 2\var g=\E_{x,y}(g(x)-g(y))^2
 \le \tfrac12\sum_{i\in I}\E_x(g(x)-g(x^i))^2 .
\end{equation}
Indeed, the estimate is trivial for $I=\varnothing$. Write one
coordinate as a sign $s$ and decompose $g(z,s)=h(z)+s k(z)$ on the
smaller cube. Averaging over the two independent signs gives the
left side for $h$ plus $2\E k^2$. The right side is the sum of the
right sides for $h$ and $k$, plus $2\E k^2$ for the deleted coordinate.
The estimate follows by induction.

\begin{proof}[Proof of Theorem~\ref{dich}]
Clearly (iii) implies (ii). Under (ii), inserting \eqref{bilip} in
\eqref{enflo} gives $m^{p-1}\le (DT)^p$ for all $m$, which is
impossible for $p>1$. We prove (i) implies (iii).

\smallskip
\noindent\textbf{Choosing a face.}
Fix $1<p\le2$ and $R_0>0$, to be specified later. By (i) there is a cube
map for which the ratio of the left side of \eqref{enflo} to the sum
on the right exceeds $R_0$. A face fixes any subset of the coordinates,
possibly none. Among all faces choose one maximizing the same ratio
for the restricted map, with antipodes taken in that face. A zero
denominator means the map is constant there by connectedness, and we
assign ratio zero to that face. Write $R>R_0$ for the maximal ratio,
$I$ for the remaining coordinates and $f$ for the restriction. Put
\[
 L=(\E d(f(x),f(-x))^p)^{1/p},\qquad
 D_S(x)=\frac{d(f(x),f(x^S))}{L},\qquad
 M_S=\E D_S^p .
\]
Set $e_i=M_{\{i\}}$ and $w_i=R e_i$. Here $L>0$, $M_I=1$, $\sum_i e_i=1/R$ and $\sum_i w_i=1$.
For every $S\subseteq I$,
\begin{equation}\label{face}
 M_S\le\sum_{i\in S}w_i\le1 .
\end{equation}
To see this, fix the coordinates outside $S$, apply maximality on
the resulting face and average over the fixed values.

\smallskip
\noindent\textbf{Small weights and concentration.}
Let $g_S=D_S^{p/2}$. For $a,b\ge0$ and $0<q\le1$ we have
$|a^q-b^q|\le|a-b|^q$. This follows by subadditivity, since
for $s+t>0$ one can divide $(s+t)^q\le s^q+t^q$ by $(s+t)^q$
and use $r^q\ge r$ on $[0,1]$.
For $J=I\setminus\{i\}$ the triangle inequality gives
$|D_I(x)-D_J(x)|\le D_{\{i\}}(x^J)$, so
$\E(g_I-g_J)^2\le e_i$. Thus \eqref{face} gives
\begin{equation}\label{atom}
 w_i\le 1-M_J=\E[(g_I-g_J)(g_I+g_J)]
 \le \sqrt{e_i}\sqrt{2M_I+2M_J}\le 2/\sqrt R .
\end{equation}

For any $S$ the triangle inequality and commutation of flips give
\[
 \E(g_S(x)-g_S(x^i))^2
 \le \E\big(D_{\{i\}}(x)+D_{\{i\}}(x^S)\big)^p
 \le 2^p e_i\le4e_i .
\]
By \eqref{poincare}, $\E_{x,y}(g_S(x)-g_S(y))^2\le2/R$.
Since $\E_{x,y}(g_S(x)+g_S(y))^2\le4M_S\le4$, we obtain
\begin{equation}\label{concentration}
 \E_x|D_S(x)^p-M_S|
 \le \E_{x,y}|g_S(x)^2-g_S(y)^2|
 \le \sqrt{8/R}\le 3/\sqrt R .
\end{equation}
Thus the same ratio controls both the largest coordinate weight
and the variation of every translated distance.

\smallskip
\noindent\textbf{A common translate.}
It suffices to treat $0<\eps\le1$ and $m\ge2$, since (i) implies the
existence of two distinct points. Set
\[
 \delta=\frac{\eps}{4m^2},\qquad N=(m+1)2^m,\qquad R_0=(16N/\delta)^2 .
\]
By continuity at $p=1$ choose $1<p\le2$ with
$(1/m+\delta)^p\ge1/m+\delta/2$. Use this $p$ and $R_0$ in the
preceding construction. By \eqref{atom} every $w_i<\delta/4$.
Assign the coordinates one by one to a block of least current
weight among $m$ initially empty blocks. That weight is at most $1/m$
before each assignment. Thus the final partition $B_1,\ldots,B_m$
satisfies $\sum_{i\in B_j}w_i\le1/m+\delta/4$ for every $j$.

Identify $\cube_m$ with subsets of $[m]$ via the negative signs.
For $A\subseteq[m]$ put $U_A=\bigcup_{j\in A} B_j$.
Sum $|D_S(x^{U_A})^p-M_S|$ over all $A$ and over the list
$S=I,B_1,\ldots,B_m$. Each of the $N$ terms has expectation at most
$3/\sqrt R$ by \eqref{concentration} and translation invariance.
The sum has expectation less than $\delta/4$. Hence some $x$ makes
every term less than $\delta/4$. Define $u(A)=f(x^{U_A})$. For all $A,j$,
\begin{align*}
 \big(d(u(A),u(A^c))/L\big)^p
 &\ge1-\delta/4\ge(1-\delta)^p,\\
 \big(d(u(A),u(A\triangle\{j\}))/L\big)^p
 &\le1/m+\delta/2\le(1/m+\delta)^p .
\end{align*}
The second bound uses \eqref{face}. For $k=|A\triangle B|\ge1$,
join $A$ to $B$ in $k$ steps for the upper bound and $B$ to $A^c$
in $m-k$ steps for the lower bound. This gives
\[
 \frac{k}{m}(1-m^2\delta)
 \le\frac{k}{m}-(m-k+1)\delta
 \le\frac{d(u(A),u(B))}{L}
 \le\frac{k}{m}(1+m\delta).
\]
For $k=0$ the two images coincide. Taking $a=L(1-m^2\delta)/m$
in \eqref{bilip} proves (iii), since
$(1+m\delta)/(1-m^2\delta)\le(1+\eps/4)/(1-\eps/4)\le1+\eps$.
\end{proof}

\section{A reversible chain on subdivided cube edges}\label{sec:paths}

\begin{proof}[Proof of Theorem~\ref{distortion}]
Let $u$ satisfy \eqref{bilip}, write $d_j(x)=d(u(x),u(x^j))$ and
$M=\max_{x,j}d_j(x)$. We have $1\le M\le Da$ and $M$ is an integer.
We will realize every cube move by a walk of the same length
$L=2(M+1)\le4M$ in the target graph.

\smallskip
\noindent\textbf{Equal lengths and parity.}
Use the uniform set $A=\cube_m\times\{0,1\}$. For $z=(x,b)$ write
$X(z)=x$, set $v(x,0)=u(x)$, and choose a neighbor $v(x,1)$ of $u(x)$.
Define
\[
 T_j(x,b)=(x^j,b\oplus(d_j(x)\bmod 2)),
\]
where $\oplus$ is addition modulo two. Since $d_j(x)=d_j(x^j)$,
$T_j$ is an involution. If $T_j z=(x^j,b')$, go from $v(z)$ to $u(x)$,
follow a shortest path to $u(x^j)$ and then go to $v(T_j z)$.
The length $b+d_j(x)+b'$ is even and at most $M+2$. Insert trips
along an edge and back to get a walk $\gamma_{z,j}(0),\ldots,
\gamma_{z,j}(L)$ of length $L$. All steps now have length exactly
one, even if the original graph is bipartite.

\smallskip
\noindent\textbf{Stationarity.}
Let $J=[m]$, $R=\{0,\ldots,L-1\}$ and give $\Omega=A\times J\times R$
the uniform law $\mu$. Define
\[
 F(z,j,r)=\gamma_{z,j}(r),\qquad
 X(z,j,r)=X(z),\qquad h_i(z,j,r)=X(z)_i .
\]
We also write $h_i(z)=X(z)_i$. For $z\in A$ and $j,k\in J$ use the
state path
\[
 B_{z,j,k}(q)=
 \begin{cases}
 (z,k,0)&q=0,\\
 (z,j,q)&0<q<L,\\
 (T_j z,k,0)&q=L.
 \end{cases}
\]
Its labels are precisely $\gamma_{z,j}(q)$, including at the endpoints.
Take $z,j,k,r$ independently uniform in $A,J,J,R$ respectively, and let
$\nu$ be the law of $(B(r),B(r+1))$, suppressing the subscripts.
Both marginals are $\mu$. In the first marginal, level zero has uniform
pair $(z,k)$ and every positive level has uniform pair $(z,j)$. In the
second marginal, level zero has pair $(T_j z,k)$, uniform conditionally
on $j$ by bijectivity, and every positive level again has pair $(z,j)$.
Each level has mass $1/L$ in either marginal.

Set $P(w,w')=(\nu(w,w')+\nu(w',w))/(2\mu(w))$. This is a reversible
transition matrix with stationary law $\mu$. Every positive transition
has adjacent labels. With $Z_0\sim\mu$, for $g:\Omega\to\mathbb R$ put
\begin{align}
 \mathcal E(g)&=\E(g(Z_1)-g(Z_0))^2
 =\E_{z,j,k,r}\big(g(B(r+1))-g(B(r))\big)^2 \notag\\
 &=2\ip{g}{(I-P)g}_{\mu}.
 \label{energy}
\end{align}
The first equality of the two expectations uses symmetry of the
squared difference, and the last formula follows by expansion.

\smallskip
\noindent\textbf{Coordinate correlations.}
For any $i\in J$ we claim
\begin{equation}\label{correlation}
 |\ip{h_i}{g}_{\mu}|\le(1+\sqrt m/2)L\sqrt{\mathcal E(g)} .
\end{equation}
For each fixed $z,j,k$ and $0\le q\le L$, Cauchy--Schwarz gives
\begin{equation}\label{path}
 |g(B(q))-g(B(0))|^2
 \le L\sum_{r=0}^{L-1}|g(B(r+1))-g(B(r))|^2 .
\end{equation}
The first marginal identity gives
$\ip{h_i}{g}_{\mu}=\E_{z,j,k,r} h_i(z)g(B(r))$.
By \eqref{path} and \eqref{energy}, replacing $B(r)$ here by $B(0)$
changes the expectation by at most $L\sqrt{\mathcal E(g)}$.
Using $h_i(T_i z)=-h_i(z)$, the remaining expectation equals
\[
 \E_{z,k} h_i(z)g(z,k,0)
 =\tfrac12\E_{z,k}h_i(z)\big(g(z,k,0)-g(T_i z,k,0)\big).
\]
By \eqref{path} at $q=L$ and $j=i$, this is bounded in absolute value
by $\tfrac12 L\sqrt{m\mathcal E(g)}$. Indeed conditioning the nonnegative
squared increments in \eqref{energy} on $j=i$ costs at most a factor $m$.
This proves \eqref{correlation}.

Take $t=144mL^2$ and $g=\sum_{s=0}^{t-1}P^s h_i$.
Then $|g|\le t$ and $|(I-P)g|=|h_i-P^t h_i|\le2$ pointwise, so
$\mathcal E(g)\le4t$. Hence
\[
 \frac1t\sum_{s=0}^{t-1}\E h_i(Z_0)h_i(Z_s)
 =\frac1t\ip{h_i}{g}_{\mu}
 \le\frac{(2+\sqrt m)L}{\sqrt t}\le\frac14 .
\]
As each sign disagreement contributes $(1-h_i(Z_0)h_i(Z_s))/2$,
\[
 \frac1t\sum_{s=0}^{t-1}\E H(X(Z_0),X(Z_s))\ge 3m/8 .
\]
For $w=(z,j,r)$ the label $F(w)$ is within $r+1\le L$ of $u(X(w))$.
By \eqref{bilip}, the triangle inequality and \eqref{edge}, averaging
over the same times gives
\[
 \frac{3am}{8}
 \le 2L+\frac1t\sum_{s=0}^{t-1}\E d(F(Z_0),F(Z_s))
 \le 2L+K\sqrt t\le14K\sqrt m\, L .
\]
The $s=0$ summand vanishes. Since $L\le4Da$, we get
$\sqrt m\le(448/3)KD\le150KD$.
\end{proof}

\section{An endpoint estimate via a weighted network}\label{sec:trace}

We now prove Theorem~\ref{endpoint} without the extraction argument.
Uniform subdivision above uses the largest edge length. To retain an
average of squared lengths, we let the paths have different lengths and
observe the walk on a set of marked vertices. First we prove a
fixed-quantile estimate for arbitrary jumps. On the cube the scalar
estimate \eqref{poincare} will then yield the second moment.

\begin{lemma}\label{geometric}
Suppose $V$ satisfies \eqref{edge}. Let $X$ be any stationary finite
reversible chain with transition matrix $P$ and law $\pi$, and let $f$
be any map of its state set into $V$. Put
$a=\E d(f(X_0),f(X_1))^2$. For $t>0$, independently choose $N\ge0$ with
$\Prb(N=k)=t^k/(1+t)^{k+1}$. For every $0<\eta\le1$,
\begin{equation}\label{quantile}
 \Prb\left(d(f(X_0),f(X_N))>342K\eta^{-3/2}\sqrt{ta}\right)\le\eta .
\end{equation}
\end{lemma}

\begin{proof}
Delete states of zero $\pi$-mass. Write $w_{xy}=\pi_xP_{xy}=w_{yx}$.
Among the pairs with $w_{xy}>0$, call those with $f(x)\ne f(y)$
positive and the rest zero. For each unordered positive pair choose a
walk from $f(x)$ to $f(y)$ of length
$3\le l_{xy}=l_{yx}\le3d(f(x),f(y))$. Use a shortest path, inserting
a two-step backtrack if the distance is one or two. Put
\[
 D=\sum_{(x,y)\ \mathrm{positive}} w_{xy}l_{xy}^2,\qquad
 \beta=\max(D,1/t),\qquad b=t\beta\ge1 .
\]
Here and below a sum indexed by $(x,y)$ uses ordered pairs. We have $D\le9a$.

\smallskip
\noindent\textbf{An auxiliary network.}
A conductance walk chooses an incident edge with probability proportional
to its positive conductance. Start with one virtual vertex $x$ labeled
$f(x)$ per state. For each unordered positive pair, join the virtual
vertices by a path of length $l_{xy}$, with conductance $l_{xy}w_{xy}$
on every edge and labels from the chosen walk. For each unordered zero
pair of distinct states insert an edge of conductance $w_{xy}$. Loops
have no effect on harmonic equations and are omitted.
Attach a path $x,a_x,m_x$ to each virtual vertex, with both
conductances $2\beta\pi_x$. The marker $m_x$ has label $f(x)$ and
$a_x$ has the label of a neighbor of $f(x)$. All path interiors are
distinct, even when labels coincide.

Prescribe boundary values $h_x$ on the markers $m_x$. Let $u$ take
these values there and be harmonic elsewhere, so each interior value is
the conductance-weighted average of its neighbors. The expected value
of $h$ at first hitting the boundary gives such an extension by
conditioning on the first step. Every component reaches a marker,
so hitting occurs almost surely. Indeed, by finiteness there is a
uniformly positive probability of hitting within a fixed number of
steps from any state. Uniqueness follows by propagating a maximum
or minimum of the difference to the boundary.

The extension is affine along each path of constant conductance.
Thus a path of length $l$ and conductance $c$ per edge has endpoint
current $(c/l)$ times the difference of endpoint values. At the
virtual vertices the values $v_x=u(x)$ therefore solve
\[
 \sum_y w_{xy}(v_x-v_y)+\beta\pi_x(v_x-h_x)=0,
 \quad\text{so}\quad
 v=\beta(\beta I+I-P)^{-1}h,\qquad u(a_x)=\tfrac12(h_x+v_x).
\]
The inverse exists by the geometric series in $P/(1+\beta)$.

\smallskip
\noindent\textbf{Removing all zero steps.}
Every nonvirtual neighbor $r$ of the virtual set has a unique virtual
neighbor $x_r$, since $l_{xy}\ge3$. Call $r$ a port and denote the
conductance of this link by $c_r$. For ports $r,s$, let $H_{rs}$
be the probability that the auxiliary walk started at $x_r$ first exits
the virtual set through $s$. This kernel is stochastic, since every
virtual vertex has an exit. We have
\begin{equation}\label{port}
 c_rH_{rs}=c_sH_{sr},\qquad H_{rs}>0\ \Longrightarrow\ f(x_r)=f(x_s).
\end{equation}
Indeed, a virtual path $x_r=x_0,\ldots,x_k=x_s$ exiting through $s$
contributes to $c_rH_{rs}$ the product of $c_rc_s$ and all its virtual
edge conductances divided by the product of the weighted degrees at
$x_0,\ldots,x_k$. Reversal preserves this expression, also for $k=0$.
The second assertion holds since every virtual-to-virtual edge joins
equal labels.

Retain all nonvirtual vertices and the edges between them. For each
unordered pair of distinct ports $r,s$ with $H_{rs}>0$, insert a fresh
two-edge path $r,z_{rs},s$ with conductance $2c_rH_{rs}$ on both edges
and middle label $f(x_r)=f(x_s)$. By \eqref{port} this is well defined,
and now every edge joins adjacent labels. Every port other than $a_{x_r}$
has a positive chance of exiting directly through $a_{x_r}$ from $x_r$.
Together with the retained edges this ensures that every component
reaches a marker.

These replacements preserve all harmonic values on the retained
vertices. The first-exit formula on the virtual set gives
$v_{x_r}=\sum_s H_{rs}u(s)$. The old outward current from $r$ towards
$x_r$ was
\[
 c_r(u(r)-v_{x_r})=\sum_{s\ne r} c_rH_{rs}(u(r)-u(s)).
\]
The right side is precisely the total current from $r$ on the new paths
when the new middle values are the arithmetic means of the endpoint
values. All other equations are unchanged.

Let $Y$ be the walk on the resulting network, with labels $g$ and
stationary law $\mu$ proportional to weighted degrees. It is reversible
since each stationary directed edge mass is proportional to its
conductance. Write $M=\{m_x\}$ for the marker set. From $m_x$ the first
step goes to $a_x$, so the harmonic value there gives the kernel of
the first positive return to $M$, identifying markers with states:
\begin{equation}\label{Q}
 Q=\tfrac12\big(I+\beta(\beta I+I-P)^{-1}\big).
\end{equation}
In particular $\pi Q=\pi$.

\smallskip
\noindent\textbf{Mass and return times.}
Write $W=\sum_{(x,y)\ \mathrm{positive}}l_{xy}w_{xy}\le D/3$.
The retained parts of the positive paths contribute total edge
conductance $D/2-W$, since two end links were deleted per path.
The marker edges contribute $2\beta$. The replacement paths contribute
\[
 4\sum_{\{r,s\},\,r\ne s}c_rH_{rs}
 \le 2\sum_r c_r=2(W+2\beta),
\]
where the sum uses unordered pairs. Hence total edge conductance is at most
$D/2+W+6\beta\le7\beta$. The sum of weighted degrees is at most $14\beta$,
and the marker degrees are $2\beta\pi_x$. Consequently
\begin{equation}\label{mass}
 \mu(M)\ge1/7,\qquad \nu:=\mu(\,\cdot\,|M),\qquad \nu(m_x)=\pi_x.
\end{equation}

Now start $Y$ in $\nu$. Let $T_0=0$ and $T_i$ be the $i$th positive
return time to $M$. Each $Y_{T_i}$ has law $\nu$ by \eqref{Q}.
Moreover, $\E_\nu T_1\le7$. Indeed,
\[
 \mu(M)\E_\nu T_1
 =\sum_{j\ge0}\Prb_\mu(Y_0\in M,\ Y_1,\ldots,Y_j\notin M)\le1 .
\]
By reversal, the terms are the probabilities of the disjoint events
that the first visit to $M$ occurs at time $j$, allowing time zero.
The Markov property at the successive returns gives $\E_\nu T_i\le7i$.

Independently choose $J\ge1$ geometrically with parameter
$\gamma=1/(2b-1)$, so $\Prb(J=j)=\gamma(1-\gamma)^{j-1}$, taking
$J=1$ when $\gamma=1$. Put $\tau=T_J$. Then
$\E_\nu\tau\le7(2b-1)\le14b$ and $Y_\tau$ has law $\nu$.
By summing the powers $Q^j$, its conditional transition kernel from
$Y_0$ is, with $\mathcal L=I-P$,
\begin{align}
 \gamma Q(I-(1-\gamma)Q)^{-1}
 &= (2\beta I+\mathcal L)
     (2\beta I+(1+1/\gamma)\mathcal L)^{-1}\notag\\
 &= \tfrac1{2b}I+\left(1-\tfrac1{2b}\right)(I+t\mathcal L)^{-1}.
 \label{clock}
\end{align}
The first identity follows from \eqref{Q}, and the second uses
$1+1/\gamma=2t\beta$. The inverses exist by geometric series.
In particular $(I+t\mathcal L)^{-1}=\sum_{k\ge0}t^kP^k/(1+t)^{k+1}$
is the required geometric-time kernel. Since $b\ge1$, a strict
nonnegative distance tail at this geometric time is at most twice
the corresponding tail at $\tau$.

\smallskip
\noindent\textbf{Comparison with deterministic times.}
Put $d_{ij}=d(g(Y_i),g(Y_j))$ and $T=\lceil56b/\eta\rceil$.
Since $\nu\le7\mu$, \eqref{edge} gives
$\E_\nu d_{0j}^2\le7K^2j$ for all $j\ge0$. We also have
$\E_\nu d_{\tau,\tau+j}^2\le7K^2j$, since $Y_\tau$ has law $\nu$
and the future from $\tau$ follows the same transitions. This follows
by conditioning on $J$ and on the time and state of the designated
return.

On $\{\tau\le T\}$ average the squared triangle inequality through
times $u=T,\ldots,2T-1$. For each path, the differences $u-\tau$
are distinct members of $\{0,\ldots,2T-1\}$. Enlarging the second
sum to that range and dropping indicators yields
\begin{align*}
 \E_\nu[\ind_{\{\tau\le T\}}d_{0,\tau}^2]
 &\le \frac2T\sum_{u=T}^{2T-1}\E_\nu d_{0u}^2
    +\frac2T\sum_{j=0}^{2T-1}\E_\nu d_{\tau,\tau+j}^2
 \le56K^2T .
\end{align*}
We have $\Prb_\nu(\tau>T)\le14b/T\le\eta/4$ and $T\le57b/\eta$.
Therefore
\[
 \Prb_\nu(d_{0,\tau}>114K\sqrt b/\eta)
 \le\eta/4+(56\cdot57/114^2)\eta\le\eta/2.
\]
By \eqref{clock} the corresponding geometric-time probability is at most
$\eta$. If $ta>\eta$, then $b=\max(1,tD)\le9ta/\eta$, proving
\eqref{quantile}. If $ta\le\eta$, use stationarity, independence and
integrality of graph distances to get
\[
 \Prb(f(X_0)\ne f(X_N))
 \le\E\sum_{j=1}^{N}\ind_{\{f(X_{j-1})\ne f(X_j)\}}
 \le t a\le\eta.
\]
This includes $a=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{endpoint}]
Fix $m\ge1$ and $f:\cube_m\to V$, and put
\[
 S=\sum_{i=1}^m\E d(f(x),f(x^i))^2 .
\]
When $S=0$ the map is constant, so assume $S>0$.
Start at a uniform $x$ and flip one independently uniform coordinate at
each step. This is a stationary reversible chain with one-step second
moment $S/m$. Apply Lemma~\ref{geometric} with $t=2m$ and $\eta=1/100$.
If $A$ is the random subset of coordinates flipped an odd number of
times by time $N$, it is independent of $x$, and
\begin{equation}\label{radius}
 \Prb(d(f(x),f(x^A))>B)\le\eta,\qquad
 B=342K\eta^{-3/2}\sqrt{2S}.
\end{equation}
For each coordinate the mean sign multiplier after $n$ steps is
$(1-2/m)^n$. At the geometric time its mean is
$1/(1+2t/m)=1/5$. Thus $\E|A|=2m/5$ and
$\Prb(|A|\ge m/3)\ge1/10$ by $|A|\le m$.
Conditionally on $|A|=k$, $A$ is a uniform $k$-subset by symmetry.
It follows from \eqref{radius} that for some $k\ge m/3$ a uniform
$k$-subset gives tail probability at most $10\eta$.

We can reach the antipode using three such sets and at most one
extra coordinate. Fix a $k$-subset $A_1$ and partition its complement
into two sets $B_2,B_3$ of size $h=\lfloor(m-k)/2\rfloor$ and a
remainder $R$ of size at most one. Since $h\le k$, take
$D\subseteq A_1$ of size $k-h$, and set $A_j=B_j\cup D$ for $j=2,3$.
Then $A_1\triangle A_2\triangle A_3\triangle R=[m]$.
Apply one uniform random permutation to all four sets, independent
of $x$, and flip them successively. Each of the first three sets
is marginally uniform of size $k$. Conditional on the permutation,
the starting point of each move is uniform since it is a fixed
translate of $x$. Thus each of the first three moves exceeds $B$
with probability at most $10\eta$. The last move has second moment
at most $S/m$ and exceeds $B$ with probability at most $\eta$
by the formula for $B$. The union bound yields
\[
 \Prb\big(G(x)\le4B\big)\ge1-31\eta\ge1/2,\qquad
 G(x)=d(f(x),f(-x)).
\]
By the triangle inequality, $\E(G(x)-G(x^i))^2$ is at most
$4\E d(f(x),f(x^i))^2$. Hence \eqref{poincare} gives $\var G\le S$.
If $\E G>4B$, the last probability bound implies
$\tfrac12(\E G-4B)^2\le S$. In all cases
\[
 \E G^2\le S+(4B+\sqrt{2S})^2\le C^2K^2 S
\]
for an absolute $C$, as required.
\end{proof}

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proofs, drafted this
manuscript and carried out internal AI reviews. No independent human
peer review is claimed.

\end{document}